\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cL}{\mathcal L}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\EE}{\mathcal E}
\newcommand{\Fkz}{F_{\mathrm{KZ}}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\CM}{CM}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\title{Algebraic independence of Bessel zeros and values,\\ and orthogonal exponentials on odd-dimensional balls}
\author{Christopher D. Long}
\date{4 January 2027}
\hypersetup{pdftitle={Algebraic independence of Bessel zeros and values, and orthogonal exponentials on odd-dimensional balls},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Assuming the proof of Schanuel's conjecture released by OpenAI in December 2026, we show that the
positive zeros of all the Bessel functions $J_{m+1/2}$, $m\ge1$, taken together, are algebraically
independent over $\Qb$. This implies that a set of orthogonal exponentials for
a ball in $\R^d$, $d\ge3$ odd, has at most $d+1$ elements, as Fuglede conjectured. A relative form of Schanuel's conjecture, taken from a further preprint, gives independence of the zeros over the
field of all ordinary periods. We also obtain a full
Manin--Mumford theorem for these zeros. Among the constants covered are the first positive solution $4.4934\ldots$ of $\tan x=x$, the minimum $-0.2172\ldots$ of $(\sin x)/x$,
the nonradial Dirichlet eigenvalues of the unit ball in $\R^3$ and the sharp Payne--P\'olya--Weinberger constants in odd dimensions.
For the other rational orders we prove cases of the Bessel--Schanuel conjecture of Binyamini, Kiro, Kozma and Pila at
algebraic arguments. For a fixed finite-dimensional space of exponential arguments it holds outside a finite set of
Bessel arguments of explicitly bounded size, where for integer orders the arguments are taken in a group of finite rank. For fixed Bessel arguments every failure is visible in one
finite-dimensional space of exponential arguments. Without Schanuel's conjecture we show that $\pi$ and $J_\kappa(x)J_{-\kappa}(x)$ are algebraically independent if $2\kappa\in\Q\setminus\Z$ and $x$ is
algebraic and neither real nor purely imaginary.
\end{abstract}

\section{Introduction}
Binyamini, Kiro, Kozma and Pila \cite{BKKP} study algebraic relations among zeros of a Bessel function
$J_\kappa$. Their main theorem bounds the number of special points of bounded height on a variety. They
also show that Schanuel's conjecture implies the algebraic independence of the positive zeros of a fixed
$J_{m+1/2}$, $m\ge1$ \cite[Prop.~8.2]{BKKP}, and that such independence implies Fuglede's conjecture on
orthogonal exponentials for the ball in odd dimension at least three \cite[Prop.~8.3]{BKKP}. A proof of
Schanuel's conjecture has since been released \cite{OAI}. This note records what follows, in a stronger
form. What was known before is listed at the end of this introduction.

Write $\cL=\{\lambda\in\C:e^\lambda\in\Qb\}$, a $\Q$-subspace of $\C$ containing $2\pi i$, and let
$\acl$ denote algebraic closure in $\C$. Let $\Fkz$ be the algebraic closure in $\C$ of the fraction field
of the ring of Kontsevich--Zagier periods. It contains $\cL$. Let $\cZ$ be the set of positive zeros of the
functions $J_{m+1/2}$, for all integers $m\ge1$. For $m=1$ these are the positive solutions of $\tan x=x$.

\begin{theorem}\label{main}
Let $a_1,\dots,a_s$ be algebraic numbers linearly independent over $\Q$.
\begin{enumerate}
\item[(i)] The numbers $e^{a_1},\dots,e^{a_s}$ and the elements of $\cZ$ are jointly algebraically
independent over $\acl\Q(\cL)$, hence over $\Qb(\pi)$.
\item[(ii)] They are jointly algebraically independent over $\Fkz$.
\end{enumerate}
Moreover $J_{m+1/2}$ and $J_{m'+1/2}$ have no common positive zero for distinct $m,m'\ge1$.
\end{theorem}
Part (i) uses Schanuel's conjecture, which is \cite[Theorem~1.1]{OAI}. Part (ii) uses instead
\cite[Theorem~8.2]{LL}. In particular no solution $x>0$ of $\tan x=x$ is algebraic over the periods.
The order $1/2$ must be excluded, since its zeros are $\pi\Z$. The last assertion is a case of Bourget's hypothesis and follows from Siegel's theorem, see \cite[Section~2]{HPS}. We include a short proof.

\begin{theorem}\label{dist}
Let $\Lambda\subset\R^n$ be a set for which every distance between distinct points has the form $c\beta$ with
$\beta\in\cZ$, where $c>0$ is fixed. Then $\Lambda$ is affinely independent. In particular $|\Lambda|\le n+1$.
\end{theorem}

\begin{corollary}[Fuglede's conjecture for balls, odd dimension]\label{fug}
Let $d\ge3$ be odd. The largest sets $\Lambda\subset\R^d$ for which the functions $e^{2\pi i\lambda\cdot u}$,
$\lambda\in\Lambda$, are pairwise orthogonal on a ball have exactly $d+1$ elements. Every such orthogonal set
is affinely independent.
\end{corollary}
This is Fuglede's conjecture on the number of orthogonal exponentials for a ball, as distinct from his conjecture on
spectral sets and tilings.
Fuglede stated finiteness for the disc \cite{F1} and proved it for balls in all dimensions at least two
\cite{F2}. No uniform bound was known. For density results see \cite{IK,Zak} and \cite[Theorem~1.5]{BKKP},
which gives a polylogarithmic bound in a box for odd $d$.

Fix $m\ge1$. As in \cite{BKKP}, a \emph{special subvariety} of $(\C^\times)^n$ for $J_{m+1/2}$ is a nonempty
subvariety defined by equations $x_i=\beta$, with $\beta$ a nonzero zero of $J_{m+1/2}$, and $x_j=\pm x_k$.

\begin{theorem}[Manin--Mumford]\label{mm}
Let $m\ge1$ and let $V\subset(\C^\times)^n$ be an algebraic subvariety over $\C$. Then $V$ contains only
finitely many maximal special subvarieties for $J_{m+1/2}$. If $V$ is defined over $\Qb$, or over $\Fkz$, each of
them is defined by equations $x_j=\pm x_k$ alone.
\end{theorem}
For these orders \cite[Theorem~1.2]{BKKP} gives a polylogarithmic bound on the number of maximal special
subvarieties of height at most $H$. That bound is uniform in families. We claim no uniformity here.

Sections~\ref{integer} and \ref{spaces} concern the remaining rational orders, where Schanuel's conjecture says nothing directly about the
values. There we prove cases of \cite[Conjecture~8.4]{BKKP}. Section~\ref{integer} combines the Siegel--Shidlovskii theorem with
complex conjugation. Section~\ref{spaces} allows arbitrary complex exponential arguments. Theorem~\ref{fixV} fixes these and varies the Bessel arguments,
and Theorem~\ref{fixx} does the reverse.

\paragraph{Relation to earlier work.}
Under Schanuel's conjecture, Marker \cite[Theorem~1.6]{Ma} proved that the equation $p(z,e^z)=0$, for $p\in\Qb[X,Y]$ irreducible and depending on both variables, has infinitely many algebraically independent
solutions. All nonzero solutions $z_i$ with $z_i\ne\pm z_j$ for $i\neq j$ are algebraically independent if the curves $p(kX,Y^k)=0$, $k\in\Z\setminus\{0\}$, are irreducible \cite[Theorem~3.3]{Ma}. Mantova \cite{Mant} treats coefficients in any finitely generated field.
Fischler and Rivoal \cite[Section~4]{FR} prove the corresponding irreducibility for $J_{m+1/2}$, $m\ge1$. They deduce from Schanuel's conjecture that an exponential polynomial over $\Qb$ vanishing at a nonzero zero of
$J_{m+1/2}$ is divisible by the one attached to $J_{m+1/2}$. So for a single order the independence of the zeros over $\Qb$ is known in this conditional form, from \cite{Ma} with \cite{FR} and from \cite{BKKP}. Theorem~\ref{main} adds
the simultaneous treatment of all orders, the exponentials $e^{a_i}$, and the larger base fields.

For the values at algebraic points, Proposition~\ref{SS} is contained in work of Zhang \cite[Theorem~3 and Corollary~1.1]{Zh}, who treats several points, all rational orders and exponentials together. Krisman had the case of integer orders
without exponentials \cite[Prop.~4.1]{K} and the case of two points for other orders \cite[Prop.~5.1]{K2}. We include a short proof. The elimination of a transcendental constant between two special points
is due to Krisman \cite{K}, and so is its use between a point and its complex conjugate for values of $E$-functions \cite{K2,K3}. Conjugation was used earlier for the exponential function by Ramachandra and Diaz, see the references in \cite{K3}. We have not
found Theorem~\ref{circle} in these papers.

A count of exceptional points as in Theorem~\ref{fixV} occurs in \cite[Theorem~1.3(b)]{K3} for $J_0,J_0'$ and a special field of constants, and in the unpublished note \cite{Scales} for
general $E$-functions. Related bounds for the loss of transcendence degree are in \cite[Remark~5.3]{K3} and, for connection values, in \cite[Theorem~5]{Zh}. Here the fields of constants are generated by exponential graphs, so that Schanuel's conjecture controls the remaining part. Theorem~\ref{fixx} uses the predimension
calculus of Kirby as in \cite{Towers}.

\paragraph{Dependence on recent preprints.}
Theorem~\ref{main}(i) rests on \cite[Theorem~1.1]{OAI}. A Lean~4 proof of that statement was released with
the preprint, and independent checks of it are reported in \cite{S}. Theorem~\ref{main}(ii) rests on
\cite[Theorem~8.2]{LL}, which in turn uses further results from the same release. We do not know of a
formal verification of it, and it has not been refereed. A second derivation of the bound we need is given in Remark~\ref{second}.
Theorem~\ref{dist}, Corollary~\ref{fug} and
Theorem~\ref{mm}, apart from the clause about $\Fkz$, use only part (i). The results of Section~\ref{spaces} use \cite[Theorem~1.1]{OAI}, except for the two statements about $\pi$ in Corollary~\ref{ex}(i) and Proposition~\ref{double}, Corollary~\ref{prod} and the relative bound \eqref{relb}. Corollary~\ref{const} rests on Theorem~\ref{main}, with part (ii) used for $\Fkz$.
Theorem~\ref{circle} and Proposition~\ref{line} use neither input. They use \cite[Theorem~1.4]{BKKP} and the Siegel--Shidlovskii theorem.

\section{Zeros and a rational function}
For $m\ge0$ put
\[
 P_m(Y)=\sum_{k=0}^m\frac{(m+k)!}{k!\,(m-k)!}\,Y^{m-k}\in\Z[Y],\qquad
 S_m(Y)=\frac{P_m(Y)}{P_m(-Y)}.
\]
Thus $P_1=Y+2$ and $P_2=Y^2+6Y+12$. In fact $S_m$ is the diagonal Pad\'e approximant of $e^Y$ of degree $m$,
so the next lemma says that the zeros are the points where the exponential agrees with this approximant.

\begin{lemma}\label{S}
Let $m\ge1$. A complex number $\beta\ne0$ is a zero of $J_{m+1/2}$ if and only if $e^{2i\beta}=S_m(2i\beta)$.
The roots of $P_m$ are nonzero and simple, and $P_m(Y)$, $P_m(-Y)$ have no common root.
\end{lemma}
\begin{proof}
Let $p(x)=\sum_{k=0}^m\frac{(m+k)!}{2^kk!(m-k)!}(i/x)^k$. By the closed forms of the Hankel functions
\cite[10.49(i)]{DLMF}, $\sqrt{\pi x/2}\,J_{m+1/2}(x)$ equals
$\tfrac12\bigl((-i)^{m+1}u_1+i^{m+1}u_2\bigr)$ with
\[
 u_1=e^{ix}p(x),\qquad u_2=e^{-ix}p(-x),
\]
and $u_1,u_2$ are linearly independent solutions of $u''+(1-m(m+1)/x^2)u=0$. At a point $x\ne0$ a nonzero
solution cannot vanish together with its derivative, and $u_1,u_2$ cannot both vanish since their Wronskian is
a nonzero constant. Now $P_m(2ix)=(2ix)^mp(-x)$ and $P_m(-2ix)=(-2ix)^mp(x)$, while
$P_m(0)=(2m)!/m!\ne0$. This gives the assertions on roots. Finally $J_{m+1/2}(\beta)=0$ means
$e^{2i\beta}p(\beta)=(-1)^mp(-\beta)$, that is $e^{2i\beta}P_m(-2i\beta)=P_m(2i\beta)$. Here
$P_m(-2i\beta)\ne0$, since otherwise $P_m(2i\beta)$ would vanish too.
\end{proof}
Let $R_m$ be the set of roots of $P_m$. By the lemma $S_m$ has exactly $m$ zeros, the elements of $R_m$, and
$m$ poles, the elements of $-R_m$. All are simple and finite, and $R_m\cap(-R_m)=\emptyset$. All zeros of
$J_{m+1/2}$ are real \cite[10.21(i)]{DLMF}, and they are symmetric about the origin.

\section{Independence of the zeros}
We need one property of the base field. Let $k\subset\C$ be algebraically closed with $\cL\subset k$.
Write $r_\cL(z)$ for the dimension of the rational span of the entries of a tuple $z$ in $\C/\cL$.
Consider the condition
\begin{equation}\label{rel}
 \trdeg_kk(z,e^z)\ \ge\ r_\cL(z)
 \quad\text{for every finite tuple $z$ whose entries are algebraic over }k(e^z).
\end{equation}

\begin{lemma}\label{base}
Condition \eqref{rel} holds for $k=\acl\Q(\cL)$ and for $k=\Fkz$.
\end{lemma}
\begin{proof}
Let $k=\acl\Q(\cL)$ and let $z_1,\dots,z_r$ be independent modulo $\cL$. If $\lambda_1,\dots,\lambda_q\in\cL$
are independent over $\Q$, so are the $q+r$ numbers $\lambda_i,z_j$. Since $e^{\lambda_i}$ is algebraic,
Schanuel's conjecture gives $\trdeg_\Q\Q(\lambda,z,e^z)\ge q+r$. As $\trdeg_\Q\Q(\lambda)\le q$, we get
$\trdeg_{\Q(\lambda)}\Q(\lambda,z,e^z)\ge r$. Any algebraic relation over $k$ involves finitely many elements
of $\cL$, so the same bound holds over $k$. For $k=\Fkz$ the condition is part of \cite[Theorem~8.2]{LL}.
\end{proof}

\begin{remark}\label{second}
For $k=\Fkz$ the bound in \eqref{rel}, for arbitrary finite tuples $z$, also follows from \cite[Theorem~A]{LL2}. We may suppose $z_1,\dots,z_r$ independent
modulo $\cL$. Take $K=\Qb(e^{z_1},\dots,e^{z_r})$ and the sum of the Kummer $1$-motives $[\Z\to\mathbb G_m]$, $1\mapsto e^{z_i}$, over $K$. Its period matrix
has entries $0,1,2\pi i$ and $z_i$, up to the choice of bases. The $e^{z_i}$ are multiplicatively independent modulo $\Qb^\times$, so the geometric monodromy has dimension $r$. The
theorem then gives $\trdeg_{\Fkz}\Fkz(z,e^z)\ge r$. Its input is a different result of the December 2026 release, on comparison in families, and
it too has not been refereed.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $k$ be as in Lemma~\ref{base}. Suppose first that $\beta>0$ is a zero of both $J_{m+1/2}$ and $J_{m'+1/2}$
with $m\ne m'$. Then $y=2i\beta$ satisfies $S_m(y)=S_{m'}(y)$. These rational functions differ, since their
degrees do, so $y$ is algebraic. Then $e^y=S_m(y)$ is algebraic too, contrary to the Hermite--Lindemann
theorem. This proves the last assertion, and each $\beta\in\cZ$ has a well-defined $m=m(\beta)$.

Let $\beta_1,\dots,\beta_n\in\cZ$ be distinct, and put $y_j=2i\beta_j$ and $m_j=m(\beta_j)$. Then
$y_j\ne\pm y_l$ for $j\ne l$. The numbers $a_i$ are independent modulo $\cL$ by Hermite--Lindemann.
After renumbering, let $y_1,\dots,y_r$ form a basis of the span of the $y_j$ modulo
$\cL+\langle a_1,\dots,a_s\rangle_\Q$. Put $E_i=e^{a_i}$.

Each $y_j$ is algebraic over $\Q(e^{y_j})$: it is a root of $P_{m_j}(Y)-e^{y_j}P_{m_j}(-Y)$, which is not the
zero polynomial because $P_{m_j}(Y)$ and $P_{m_j}(-Y)$ are not proportional. So \eqref{rel} applies to
$(a_1,\dots,a_s,y_1,\dots,y_r)$. Since $e^{y_j}=S_{m_j}(y_j)$, it gives
\[
 \trdeg_kk(E_1,\dots,E_s,y_1,\dots,y_r)\ge s+r .
\]
Hence $E_1,\dots,E_s,y_1,\dots,y_r$ are algebraically independent over $k$. It remains to show $r=n$.

Suppose $r<n$ and write
\[
 y_n=\lambda+\sum_ip_ia_i+\sum_{j\le r}q_jy_j,\qquad \lambda\in\cL,\quad p_i,q_j\in\Q .
\]
Let $D\ge1$ be a common denominator of the $p_i,q_j$, put $m=m_n$ and $c=\lambda+\sum p_ia_i\in k$.
Raising $e^{y_n}=S_m(y_n)$ to the power $D$ gives
\begin{equation}\label{id}
 S_m\Bigl(c+\sum_jq_jy_j\Bigr)^D=e^{D\lambda}\prod_iE_i^{Dp_i}\prod_jS_{m_j}(y_j)^{Dq_j}.
\end{equation}
By independence this is an identity of rational functions over $k$ in the variables $E_i,y_j$. The left side does not
involve the $E_i$, so all $p_i=0$ and $c=\lambda$. We distinguish three cases.

\emph{All $q_j=0$.} Then $y_n=\lambda$ and $S_m(\lambda)=e^\lambda$ is algebraic. As $S_m$ is nonconstant
with rational coefficients, $\lambda=y_n$ is a nonzero algebraic number with algebraic exponential. This contradicts
Hermite--Lindemann.

\emph{At least two $q_j$ are nonzero.} For $\rho\in R_m$ the left side vanishes along the hyperplane
$\lambda+\sum q_jy_j=\rho$. The divisor of the right side is supported on hyperplanes $y_j=\mathrm{const}$.
This is impossible.

\emph{Exactly one $q_j=q$ is nonzero.} The zeros of the left side in $y_j$ are the points $(\rho-\lambda)/q$,
$\rho\in R_m$, each of order $D$. Those of the right side are the points of $R_{m_j}$ if $q>0$, or of $-R_{m_j}$ if
$q<0$, each of order $D|q|$. Hence $|q|=1$, and in either case comparison of the two sets gives
$R_m-\lambda=R_{m_j}$. Comparing the poles in the same way gives $-R_m-\lambda=-R_{m_j}$. Add the sums of the elements of
these sets. The sets have $m=m_j$ elements, and we find $-2m\lambda=0$. Thus $\lambda=0$ and $y_n=\pm y_j$, a contradiction.

So $r=n$. The factor $2i$ lies in $k$, and the theorem follows.
\end{proof}

\section{Distance sets and orthogonal exponentials}
For $N\ge2$ points with mutual distances $d_{ij}$ let $\CM_N(d)$ be the Cayley--Menger determinant, the
determinant of the symmetric matrix of size $N+1$ with rows indexed $0,\dots,N$, zero diagonal, entries
$1$ elsewhere in row and column $0$, and entries $d_{ij}^2$ otherwise. It is a polynomial in the $d_{ij}$ with integer coefficients, homogeneous of
degree $2(N-1)$. It vanishes exactly when the $N$ points are affinely dependent \cite[\S9.7]{Be}.

\begin{proof}[Proof of Theorem~\ref{dist}]
It suffices to treat finite $\Lambda$, say with $N\ge2$ points, as affine independence of every finite subset gives the
claim. Let $\beta_1,\dots,\beta_q$ be the distinct elements of $\cZ$ with $c\beta_\nu$ occurring as a distance.
If the points were affinely dependent, homogeneity would allow us to cancel $c$ and obtain
$G(\beta_1,\dots,\beta_q)=0$. Here $G\in\Z[T_1,\dots,T_q]$ results from $\CM_N$ by replacing each $d_{ij}$ by the
variable of its value. Setting all $T_\nu=T$ gives, as in \cite[proof of Prop.~8.3]{BKKP},
\[
 \CM_N(T,\dots,T)=(-1)^N N\,T^{2(N-1)}\ne0 .
\]
So $G\ne0$, contrary to Theorem~\ref{main}(i).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{fug}]
Translation and dilation reduce to the unit ball, at the cost of scaling $\Lambda$. The Fourier transform of the indicator function of the unit ball
in $\R^d$ at $\xi\neq0$ is $|\xi|^{-d/2}J_{d/2}(2\pi|\xi|)$. Hence orthogonality means that $2\pi|\lambda-\lambda'|$ is a
zero of $J_{d/2}$ for all distinct $\lambda,\lambda'\in\Lambda$. Since $d=2m+1$ with $m\ge1$, Theorem~\ref{dist}
applies. For existence take a regular simplex in $\R^d$ with edge $\beta/2\pi$, where $\beta$ is any positive zero.
\end{proof}

\section{Spectra of odd-dimensional balls and some constants}
Let $j_{\nu,k}$ be the $k$-th positive zero of $J_\nu$. The Dirichlet eigenvalues of the unit ball in $\R^d$ are the numbers $j_{l+d/2-1,k}^2$ with $l\ge0$, $k\ge1$ \cite[Section~2]{FLPS}. By a theorem of Ashbaugh and Benguria \cite{AB}
the constant
\[
 C_d=\frac{j_{d/2,1}^2}{j_{d/2-1,1}^2}
\]
is the maximum of the ratio $\lambda_2/\lambda_1$ of the first two Dirichlet eigenvalues over bounded domains in $\R^d$. The sharp bound for $(\lambda_2+\dots+\lambda_{d+1})/\lambda_1$ is $d\,C_d$ \cite{CY}.

\begin{corollary}\label{const}
Each of the following families is algebraically independent over $\acl\Q(\cL)$ and over $\Fkz$.
\begin{enumerate}
\item[(i)] The distinct Dirichlet eigenvalues of the unit balls in $\R^d$, for all odd $d\ge3$ together, without the radial eigenvalues $\pi^2k^2$ for $d=3$.
\item[(ii)] The constants $C_3,C_5,C_7,\dots$.
\item[(iii)] The values of $(\sin x)/x$ at its critical points $x>0$.
\end{enumerate}
In each case the numbers $e^{a_1},\dots,e^{a_s}$ of Theorem~\ref{main} may be added to the family.
\end{corollary}
\begin{proof}
Let $k$ be one of the two fields. It contains $\pi$. For odd $d$ the orders $l+d/2-1$ are of the form $m+1/2$ with $m\ge0$, and $m=0$ occurs only for $d=3$, $l=0$. So the numbers in (i) are the squares of the elements of $\cZ$, and Theorem~\ref{main} applies.
Put $\beta_m=j_{m+1/2,1}$, so that $\beta_0=\pi$ and $C_{2m+1}=\beta_m^2/\beta_{m-1}^2$ for $m\ge1$. Since $\beta_m^2=\pi^2C_3C_5\cdots C_{2m+1}$, the fields $k(C_3,\dots,C_{2m+1})$ and $k(\beta_1^2,\dots,\beta_m^2)$ agree. This proves (ii).
The critical points in (iii) are the positive solutions $x$ of $\tan x=x$, which are the zeros of $J_{3/2}$. There $(\sin x)^2/x^2=1/(1+x^2)$, so each of $x$ and the critical value is algebraic over the field generated by the other. This proves (iii).
\end{proof}
In particular none of these numbers is a period in the sense of Kontsevich and Zagier, and none is algebraic over the field generated by $\pi$, logarithms of algebraic numbers, zeta values $\zeta(n)$ and Gamma values $\Gamma(r)$, $n\ge2$, $r\in\Q_{>0}$.
Siegel proved that the nonzero zeros of $J_\nu$, $\nu\in\Q$, are transcendental. We do not know a proof without Schanuel's conjecture that $C_d$ is transcendental for a single $d$.
For even $d$ our methods say nothing about $C_d$. Here are the first examples, rounded.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
First positive solution of $\tan x=x$ & $4.493409457909064$\\
First positive zero of $J_{5/2}$ & $5.763459196894550$\\
Second Dirichlet eigenvalue of the unit ball in $\R^3$ & $20.190728556426630$\\
$C_3$ & $2.045748515938296$\\
$C_5$ & $1.645183918026345$\\
Minimum of $(\sin x)/x$ & $-0.217233628211222$\\
\bottomrule
\end{tabular}
\end{center}

\section{Manin--Mumford}
\begin{lemma}\label{defect}
Let $\cZ$ be algebraically independent over a field $k_0$ and let $K\supset k_0$ be a finitely generated extension in
$\C$. There is a finite set $F\subset\cZ$ such that $\cZ\setminus F$ is algebraically independent over $K(F)$.
If $K=k_0$ we may take $F=\emptyset$.
\end{lemma}
\begin{proof}
For finite $A\subset\cZ$ put $d(A)=|A|-\trdeg_KK(A)\ge0$. Since $\trdeg_{k_0}K(A)\ge|A|$, we have
$d(A)\le\trdeg_{k_0}K$. Choose $F$ with $d(F)$ maximal. For finite $B\subset\cZ\setminus F$ the inequality
$d(F\cup B)\le d(F)$ says $\trdeg_{K(F)}K(F\cup B)\ge|B|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mm}]
Let $k_0=\Qb$, or $k_0=\Fkz$ for the last clause, and let $V$ be defined over $K$, finitely generated over $k_0$. Take $F$
from Lemma~\ref{defect}. Let $b=(b_1,\dots,b_n)\in V$ be a special point. Write $b_j=\sigma_j\beta_{(j)}$ with
$\sigma_j=\pm1$ and $\beta_{(j)}\in\cZ$. Let $T_b$ be the special subvariety given by $x_j=b_j$ whenever
$\beta_{(j)}\in F$ and by $x_j=\sigma_j\sigma_lx_l$ whenever $\beta_{(j)}=\beta_{(l)}\notin F$. It is irreducible, it
is defined over $K(F)$, and its dimension is the number of distinct $\beta_{(j)}$ outside $F$. By the choice of $F$ this is the
transcendence degree of $K(F)(b)$ over $K(F)$. So $b$ is a generic point of $T_b$ over $K(F)$, and $T_b\subset V$.

Only finitely many varieties $T_b$ arise, since $F$ is finite. Let $T\subset V$ be any special subvariety. Its
special points are Zariski dense in it, because $J_{m+1/2}$ has infinitely many zeros, and each lies in one of the
finitely many $T_b$. As $T$ is irreducible, $T\subset T_b\subset V$ for some $b$. Thus every maximal special subvariety
is one of the $T_b$. When $K=k_0$ we have $F=\emptyset$, so no constant coordinates occur.
\end{proof}
The same proof applies when the $j$-th coordinate uses its own order $m_j+1/2$, $m_j\ge1$, if equations $x_j=\pm x_k$ are allowed only for $m_j=m_k$ and constants in the $j$-th coordinate are zeros of $J_{m_j+1/2}$.

\section{Algebraic arguments and conjugation}\label{integer}
Let $\kappa\in\Q\setminus(\Z+\frac12)$. Following \cite[\S8]{BKKP}, let $W_\kappa^*$ be the fundamental matrix of Bessel's equation formed from
$J^*_\kappa=\Gamma(\kappa+1)J_\kappa$ and $J^*_{-\kappa}$ if $\kappa\notin\Z$. For an integer $N\ge0$ it is formed from $J_N$ and
$Y_N^*=\frac\pi2Y_N-(\gamma-\log2)J_N$, where $\gamma$ is Euler's constant. Negative integers give the same matrices up to sign. Their conjecture reads
\begin{equation}\label{BS}
 \trdeg_\Q\Q\bigl(y,e^y,x,W_\kappa^*(x_1),\dots,W_\kappa^*(x_n)\bigr)\ge M+3n
\end{equation}
for $y\in\C^M$ with entries linearly independent over $\Q$ and $x\in(\C^\times)^n$ with $x_i\ne\pm x_j$ for $i\neq j$. All
determinations are allowed. From the series for $Y_N$ \cite[\S8]{BKKP},
\begin{equation}\label{A}
 Y_N^*(x)=J_N(x)\log x+A_N(x),
\end{equation}
where $A_N$ is a Laurent series in $x$ with rational coefficients, converging for $x\ne0$, and $x^NA_N(x)$ is an $E$-function.
Moreover $A_N(-x)=(-1)^NA_N(x)$, as for $J_N$. The Wronskian of $J_N,Y_N^*$ is $1/x$, and so
\begin{equation}\label{W}
 x\,(J_NA_N'-J_N'A_N)=1-J_N^2 .
\end{equation}
For $\kappa\notin\Z$ the functions $x^{\mp\kappa}J^*_{\pm\kappa}(x)$ are $E$-functions up to algebraic factors, and
\begin{equation}\label{Wk}
 x\,\bigl(J^*_\kappa (J^*_{-\kappa})'-(J^*_\kappa)'J^*_{-\kappa}\bigr)=-2\kappa .
\end{equation}
For $a\in\Qb^\times$ put
\[
 g_\kappa(a)=\bigl(J_N(a),J_N'(a),A_N(a)\bigr)\ \ (\kappa=\pm N\in\Z),\qquad
 g_\kappa(a)=\bigl(J_\kappa^*(a),(J_\kappa^*)'(a),J_{-\kappa}^*(a)\bigr)\ \ (\kappa\notin\Z).
\]
In the second case a change of branch multiplies the entries by roots of unity.

\begin{proposition}\label{SS}
Let $a_1,\dots,a_n$ be nonzero algebraic numbers with $a_i\ne\pm a_j$ for $i\ne j$, and let $c_1,\dots,c_s$ be
algebraic numbers linearly independent over $\Q$. The $s+3n$ numbers $e^{c_1},\dots,e^{c_s}$ and the entries of
$g_\kappa(a_1),\dots,g_\kappa(a_n)$
are algebraically independent over $\Q$. In particular $J_\kappa(a_i)\ne0$.
\end{proposition}
This is contained in \cite[Theorem~3 and Corollary~1.1]{Zh}, up to normalization. For integer orders and without the exponentials it is \cite[Proposition~4.1]{K}. We give a proof from \cite{BKKP}.
\begin{proof}
Let $\kappa=N$ be an integer and consider the corresponding functions $e^{c_jz}$, $J_N(a_iz)$, $J_N'(a_iz)$, $A_N(a_iz)$. In \cite[Theorem~1.4]{BKKP} take
the exponential pair $(z,\log z)$, the arguments $-ic_jz$ in order $1/2$, and the arguments $a_iz$ in order $N$. The two
exceptional cases do not occur. Since $\log z$ and the $c_jz$ are linearly independent over $\Q$ modulo $\C$, and $a_i\ne\pm a_j$, the theorem
gives transcendence degree at least $s+3n+1$ over $\C(z)$ for the field generated by $\log z$, the $e^{c_jz}$ and the
$W_N^*(a_iz)$, up to algebraic extension. By \eqref{A} and \eqref{W} this field is algebraic over the one generated by
$\log z$ and our $s+3n$ functions. So these functions are algebraically independent over $\C(z)$.

After multiplying $A_N(a_iz)$ by $(a_iz)^N$ and adjoining derivatives, we have $E$-functions satisfying a homogeneous linear system over $\Qb(z)$
with no finite singularity except $0$. Indeed the Bessel operator $x^2\partial^2+x\partial+x^2-N^2$ maps $A_N$ to $-2xJ_N'$. By \eqref{W} the
derivatives do not change the transcendence degree over $\C(z)$. The Siegel--Shidlovskii theorem \cite{Sh}, in the
refined form of \cite{B}, at $z=1$ shows that the values have transcendence degree $s+3n$. If some
$J_N(a_i)$ vanished then \eqref{W} would give $-a_iJ_N'(a_i)A_N(a_i)=1$. The values at $a_i$, including $A_N'(a_i)$,
would then contribute at most two to the transcendence degree, and the values at each remaining $a_l$ at most three by \eqref{W}, a contradiction.
So every $J_N(a_i)\ne0$, each $A_N'(a_i)$ is a rational function of the listed values, and these are
independent.

If $\kappa\notin\Z$ omit the pair $(z,\log z)$ and use the exponential pairs $(e^{c_jz},c_jz)$. The theorem gives degree $s+3n$ over $\C(z)$. The $E$-functions
$x^{\mp\kappa}J^*_{\pm\kappa}$ at $x=a_iz$ and their derivatives satisfy a linear system with no finite singularity except $0$. At $z=1$ they agree with the entries of
$W_\kappa^*(a_i)$ up to an invertible algebraic transformation. The rest of the argument is the same with \eqref{Wk} in place of \eqref{W}.
\end{proof}

\begin{theorem}\label{circle}
Let $N\ge0$, let $x$ be algebraic with $|x|=1$, and let $y_1,\dots,y_M$ be algebraic and linearly independent over $\Q$. For
every determination of $\log x$ in \eqref{A},
\[
 \trdeg_\Q\Q\bigl(y,e^y,x,W_N^*(x)\bigr)=M+3 .
\]
\end{theorem}
\begin{proof}
Let $\ell$ be the chosen value of $\log x$ and $Y=J_N(x)\ell+A_N(x)$. By Proposition~\ref{SS} and the Wronskian the field
in question is algebraic over $\Q(e^y,J_N(x),J_N'(x),Y)$, and the first $M+2$ generators are independent. We must show that $Y$ is not
algebraic over $K=\Q(e^y,J_N(x),J_N'(x))$. Suppose it is.

Since $|x|=1$, the number $\ell$ is purely imaginary. The functions $J_N,A_N$ have real coefficients. Conjugating,
we see that $\overline Y=-J_N(\bar x)\ell+A_N(\bar x)$ is algebraic over $\overline K$, and elimination of $\ell$ gives
\begin{equation}\label{elim}
 J_N(\bar x)\,Y+J_N(x)\,\overline Y=J_N(\bar x)A_N(x)+J_N(x)A_N(\bar x).
\end{equation}
The left side is algebraic over $L_0=\Q(e^y,e^{\bar y},J_N(x),J_N'(x),J_N(\bar x),J_N'(\bar x))$. Up to algebraic extension $L_0$ is
generated by the exponentials of a basis of the rational span of the $y_j,\bar y_j$ and by values of $J_N,J_N'$.
If $\bar x\ne\pm x$, Proposition~\ref{SS} for the points $x,\bar x$ shows that $A_N(x),A_N(\bar x)$ are algebraically independent over
$L_0$. Their coefficients in \eqref{elim} are nonzero, a contradiction. If $\bar x=\pm x$, parity turns the right side of
\eqref{elim} into $\pm2J_N(x)A_N(x)$, which is transcendental over $L_0$ by the same proposition. This is again a contradiction.
\end{proof}

For a nonzero algebraic $x$ with a chosen logarithm $\ell$, call $(x,\ell)$ \emph{exceptional} for $N$ if
$J_N(x)\ell+A_N(x)$ is algebraic over $\Q(e^y,J_N(x),J_N'(x))$ for some finite tuple $y$ of algebraic numbers. If $(x,\ell)$ is
not exceptional, \eqref{BS} with $n=1$ holds at $x$ with $\log x=\ell$ for all algebraic $y_1,\dots,y_M$ independent over $\Q$.

The next statement uses Krisman's elimination between two points.
\begin{proposition}\label{line}
For each $N$ and each $\ell_0\ne0$, there is at most one exceptional pair $(x,\ell)$ with $\ell\in\Q^\times\ell_0$.
\end{proposition}
\begin{proof}
Let $(x_1,\ell_1)$ and $(x_2,r\ell_1)$ be distinct exceptional pairs with $r\in\Q^\times$, so that $r\neq1$. If $x_2=\pm x_1$ then
$(r-1)\ell_1\in\pi i\Z$, so $\ell_1$ is purely imaginary and $|x_1|=1$. This is excluded by Theorem~\ref{circle}.
Otherwise let $Y_1,Y_2$ be the two values. Then
\[
 rJ_N(x_2)Y_1-J_N(x_1)Y_2=rJ_N(x_2)A_N(x_1)-J_N(x_1)A_N(x_2)
\]
is algebraic over a field generated by exponentials of algebraic numbers and the values of $J_N,J_N'$ at $x_1,x_2$. This contradicts Proposition~\ref{SS}.
\end{proof}
For example, among the numbers $2^q$, $q\in\Q^\times$, with real logarithms, at most one is exceptional. We know no method to
exclude the last one. That would require separating $\log2$ from values of $E$-functions.

Other inputs say more about $Y_N$ itself. Under the comparison inputs listed there, \cite[Corollary~6]{LW} shows that $Y_0(x)/J_0(x)$ is transcendental over the ordinary periods for every nonzero algebraic $x$, and that
all nonzero zeros of $Y_N$ are transcendental. This does not give \eqref{BS}, which asks for independence from $J_N(x)$ and $J_N'(x)$ as well.

\section{Arbitrary exponential arguments}\label{spaces}
In this section all $x_i$ are nonzero algebraic numbers and the $y_j$ are arbitrary complex numbers. Spaces $V,H,\ldots$ are finite-dimensional rational subspaces of $\C$. Put
\[
 K_V=\acl\Q(V,\exp V),\qquad \delta(V)=\trdeg_\Q K_V-\dim V .
\]
A rational basis of $V$ and its exponentials generate $K_V$ up to algebraic closure. Schanuel's conjecture is the statement $\delta\ge0$. As in \cite{Towers}, call $V$
\emph{tight} if $\delta(V)=0$. Let $\EE$ be the algebraic closure of the field generated by all $e^a$, $a\in\Qb$, and put
\[
 b(V)=\trdeg_{\EE}\EE K_V .
\]

\begin{lemma}\label{b}
Put $d=\dim V/(V\cap\Qb)$. Then $b(V)\le2d$ and $d\le b(V)\le d+\delta(V)$. In particular $b(V)=d$ if $V$ is tight.
\end{lemma}
\begin{proof}
Let $A=V\cap\Qb$. Each basis element of a complement of $A$ contributes itself and its exponential, which proves the first bound. By the
Lindemann--Weierstrass theorem $\trdeg_\Q K_{A'}=\dim A'$ for all $A'\subset\Qb$. Since $K_A\subset\EE$, we get $b(V)\le\trdeg_{K_A}K_V=\dim V+\delta(V)-\dim A$. For the
lower bound let $A\subset A'\subset\Qb$. Schanuel's conjecture for $V+A'$ gives
\[
 \trdeg_{K_{A'}}K_{A'}K_V\ge\dim(V+A')-\dim A'=\dim V-\dim A .
\]
Any algebraic relation over $\EE$ is defined over some $K_{A'}$. Only the lower bound uses Schanuel's conjecture.
\end{proof}

\subsection{Fixed exponential arguments}
\begin{theorem}\label{fixV}
Let $V\subset\C$ be a finite-dimensional rational space.
\begin{enumerate}
\item[(i)] Let $\kappa\in\Q$ with $2\kappa\notin\Z$. There is a set $X\subset\Qb^\times$, the union of at most $b(V)$ pairs $\{a,-a\}$, such that
\eqref{BS} holds for all $y_1,\dots,y_M\in V$ linearly independent over $\Q$ and all $x_1,\dots,x_n\in\Qb^\times\setminus X$ with $x_i\neq\pm x_j$.
\item[(ii)] Let $\kappa\in\Z$ and let $\Gamma\subset\Qb^\times$ be a subgroup of finite rank $r$. The same holds for $x_1,\dots,x_n\in\Gamma\setminus X$, where $X$ is the union of at most
$b(V)+r+1$ pairs.
\end{enumerate}
The set $X$ does not depend on $M$, $n$, $y$, $x$ or the determinations.
\end{theorem}
\begin{proof}
In (i) let $K=\EE K_V$. In (ii) let $V'=V+\{\lambda\in\C:e^{\lambda}\in\Gamma\}_\Q$, where the subscript denotes the rational span, and let $K=\EE K_{V'}$. This span has dimension $r+1$, and the exponentials of its
elements are algebraic. So $b=\trdeg_{\EE}K$ is at most $b(V)$ in (i) and at most $b(V)+r+1$ in (ii).

Choose one element from each pair $\{a,-a\}$ in $\Qb^\times$, respectively in $\pm\Gamma$, and list these elements in a sequence. Go through the sequence. Retain $a$ if $g_\kappa(a)$ has
transcendence degree three over the field generated by $K$ and all $g_\kappa(a')$ with $a'$ retained earlier. Otherwise discard $a$.
Consider an initial segment in which $p$ elements are retained and $q$ are discarded. The values $g_\kappa$ at all $p+q$ elements generate a field of transcendence degree
at most $3p+2q$ over $K$. By Proposition~\ref{SS} their transcendence degree over $\EE$ is $3(p+q)$. Passing from $\EE$ to $K$ lowers it by at most $b$.
Hence $3(p+q)-b\le3p+2q$, that is $q\le b$. Let $X$ consist of all $\pm a$ with $a$ discarded.

Let $x_1,\dots,x_n$ be as in the statement. We may replace $x_i$ by $-x_i$, since $g_\kappa(-a)$ and $g_\kappa(a)$ agree up to roots of unity. By construction the $g_\kappa(x_i)$ have joint transcendence degree $3n$ over $K$. For
every determination $K(W_\kappa^*(x_i))$ contains the entries of $g_\kappa(x_i)$ up to roots of unity. In (ii) this holds since $\log x_i\in K$, by \eqref{A}. Hence
\begin{equation}\label{relb}
 \trdeg_KK\bigl(W_\kappa^*(x_1),\dots,W_\kappa^*(x_n)\bigr)=3n .
\end{equation}
So far Schanuel's conjecture was not used. As $y$ and $e^y$ have entries in $K$,
\[
 \trdeg_\Q\Q(y,e^y,x,W_\kappa^*(x))\ \ge\ \trdeg_\Q\Q(y,e^y)+\trdeg_KK(W_\kappa^*(x))\ \ge\ M+3n
\]
by Schanuel's conjecture.
\end{proof}
The count of discarded points is the one in \cite[Section~4]{Scales}, where $E$-functions are evaluated over fields of finite transcendence degree over $\EE$. The unpublished note \cite{LB} applies it to $K_0,K_1$ and $E_1$ on sets of finite multiplicative rank. See also \cite[Remark~5.3]{K3}. Krisman's \cite[Theorem~6.2]{K} has a similar
dependence on the rank for the exponential integral. For $V\subset\Qb$ we have $b(V)=0$, and then \eqref{BS} holds in case (i) without exceptions. If $\Gamma$ consists of positive real numbers and only real logarithms are allowed, the bound in (ii) improves to $b(V)+r$, since $2\pi i$ is not needed.

\begin{corollary}\label{ex}
Let $\kappa\in\Q$ with $2\kappa\notin\Z$. In each case let $x_1,\dots,x_n$ be nonzero algebraic numbers with $x_i\ne\pm x_j$ for $i\ne j$, outside a union of at most $b$ pairs $\{a,-a\}$ that depends only on $\kappa$ and the numbers in question.
\begin{enumerate}
\item[(i)] The number $\pi$ is transcendental over $\Q(W_\kappa^*(x_1),\dots,W_\kappa^*(x_n))$, with $b=1$.
\item[(ii)] Let $e_1=e$ and $e_{j+1}=\exp(e_j)$. Then $e_1,\dots,e_{m+1}$ and the $3n$ entries of the $g_\kappa(x_i)$ are algebraically independent, with $b=m$.
\item[(iii)] Let $\beta_1,\dots,\beta_q\in\cZ$ be distinct. Then $\beta_1,\dots,\beta_q$ and the $3n$ entries of the $g_\kappa(x_i)$ are algebraically independent, with $b=q$.
\item[(iv)] Let $u$ be a finite tuple in one of the fields $\mathcal T_k^{\mathrm{lin}}$, $\mathcal T_k^{\mathrm{alg}}$ of \cite{Towers}. There is a tight $V$ with $u\subset K_V$, and
$\trdeg_\Q\Q(u,W_\kappa^*(x))=\trdeg_\Q\Q(u)+3n$ with $b=\dim V/(V\cap\Qb)$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (i) take $V=\Q\pi i$. Here $b(V)\le1$ is clear, and \eqref{relb} with the transcendence of $\pi$ gives the claim without Schanuel's conjecture. For (ii) let $V$ be spanned by $1,e_1,\dots,e_m$. By induction and Schanuel's conjecture $e_1,\dots,e_{m+1}$ are
algebraically independent, so $V$ has dimension $m+1$, is tight, and meets $\Qb$ in $\Q$. For (iii) let $V$ be spanned by the $2i\beta_j$. Lemma~\ref{S} gives $K_V=\acl\Q(\beta_1,\dots,\beta_q)$.
By Theorem~\ref{main} the $\beta_j$ are algebraically independent over $\Qb$. So $V$ is tight of dimension $q$ and $V\cap\Qb=0$. In (iv) the space $V$ exists by the definition of the fields, which are unions of directed families of fields $K_V$ with $V$ tight \cite[Lemma~2]{Towers}. In the proof of Theorem~\ref{fixV}
we have $\trdeg_{K_V}K_V(W_\kappa^*(x))=3n$, and the remaining assertions follow, since $\Q(u)\subset K_V$.
\end{proof}
The tower operations of \cite{Towers} include exponentials, logarithms, Lambert inversion and isolated solutions of exponential systems. For them the bound is one exceptional pair for each dimension of $V$ modulo $\Qb$, where Lemma~\ref{b} allows two in general.

For points off the axes Krisman's doubling argument \cite[Lemma~2.1]{K3} removes the exceptions when $b(V)\le1$ and $V$ is stable under conjugation.
\begin{proposition}\label{double}
Let $\kappa\in\Q$ with $2\kappa\notin\Z$, and let $V$ be stable under complex conjugation with $b(V)\le1$. Then \eqref{BS} holds for all $y_1,\dots,y_M\in V$ linearly independent over $\Q$ and all $x_1,\dots,x_n\in\Qb^\times$
with $x_i\ne\pm x_j$ for $i\ne j$ and $x_i\ne\pm\overline{x_j}$ for all $i,j$. In particular $\pi$ is then transcendental over $\Q(W_\kappa^*(x_1),\dots,W_\kappa^*(x_n))$.
\end{proposition}
\begin{proof}
The fields $\EE$ and $K=\EE K_V$ are stable under conjugation. Since $\kappa$ is real, the entries of $g_\kappa(\overline{x_i})$ are the conjugates of those of $g_\kappa(x_i)$ up to roots of unity. So the two tuples
$(g_\kappa(x_i))_i$ and $(g_\kappa(\overline{x_i}))_i$ have the same transcendence degree $t$ over $K$. The $2n$ points $x_i,\overline{x_i}$ are distinct up to sign, and Proposition~\ref{SS} gives
$6n\le b(V)+2t\le1+2t$. Hence $t=3n$, and the last step in the proof of Theorem~\ref{fixV} applies. For the last statement take $V=\Q\pi i$. As in Corollary~\ref{ex}(i) it does not need Schanuel's conjecture.
\end{proof}
For larger $b(V)$ the same argument gives $t\ge3n-\lfloor b(V)/2\rfloor$. The condition $x_i\neq\pm\overline{x_i}$ says that $x_i$ is neither real nor purely imaginary. For order zero and the pair $J_0,J_0'$ see \cite[Theorem~1.3(a)]{K3}, over a larger field of constants.

\begin{corollary}\label{prod}
Let $\kappa\in\Q$ with $2\kappa\notin\Z$. For algebraic $x\ne0$, outside at most one pair $\{a,-a\}$ that depends on $\kappa$, the numbers $\pi$ and $J_\kappa(x)J_{-\kappa}(x)$ are algebraically independent. An exceptional $a$ is real or purely imaginary. In particular, if $z$ is algebraic and $z^3\notin\R$, then
$\pi$ and $\operatorname{Bi}(z)^2-3\operatorname{Ai}(z)^2$ are algebraically independent. This does not use Schanuel's conjecture.
\end{corollary}
\begin{proof}
The product is taken with the same branch of $x^\kappa$ in both factors and is then a single-valued even function of $x$. Since $\Gamma(1+\kappa)\Gamma(1-\kappa)=\pi\kappa/\sin\pi\kappa$,
\[
 J_\kappa(x)J_{-\kappa}(x)=\frac{\sin\pi\kappa}{\pi\kappa}\,J_\kappa^*(x)J_{-\kappa}^*(x).
\]
If $W_\kappa^*(x)$ has transcendence degree $3$ over $\Q(\pi)$, then $\pi,J^*_\kappa(x),J^*_{-\kappa}(x)$ are algebraically independent, and so are $\pi$ and the product. By Corollary~\ref{ex}(i) and its proof this holds for all $x$ outside one pair, and by Proposition~\ref{double} for all $x$ that are neither real nor purely imaginary.
For the Airy functions put $\zeta=\frac23z^{3/2}$. From $\operatorname{Ai}(z)=\frac{\sqrt z}3\bigl(I_{-1/3}(\zeta)-I_{1/3}(\zeta)\bigr)$ and $\operatorname{Bi}(z)=\sqrt{z/3}\,\bigl(I_{-1/3}(\zeta)+I_{1/3}(\zeta)\bigr)$ \cite[9.6.2, 9.6.4]{DLMF} one gets
\[
 \operatorname{Bi}(z)^2-3\operatorname{Ai}(z)^2=\tfrac{4z}3\,I_{1/3}(\zeta)I_{-1/3}(\zeta)=\tfrac{4z}3\,J_{1/3}(i\zeta)J_{-1/3}(i\zeta).
\]
The number $i\zeta$ is real or purely imaginary exactly when $\zeta^2=\frac49z^3$ is real.
\end{proof}
For example $J_{1/3}(1+i)J_{-1/3}(1+i)=0.4755\ldots-0.8636\ldots i$ is transcendental. The two-point elimination for Airy functions is in \cite{K}.

\subsection{Fixed Bessel arguments}
Now fix $\kappa\in\Q\setminus(\Z+\frac12)$, algebraic $x_1,\dots,x_n$ with $x_i\neq\pm x_j$, and determinations. Let $W$ be the tuple of all entries of the matrices $W_\kappa^*(x_i)$ and put
\[
 D(V)=\trdeg_\Q\Q(V,\exp V,W)-\dim V-3n .
\]
So \eqref{BS} for a basis $y$ of $V$ is the inequality $D(V)\ge0$.

\begin{theorem}\label{fixx}
\begin{enumerate}
\item[(i)] The function $D$ has a minimum, at least $-3n$, and there is a smallest space $H$ where it is attained. For every $V$
\[
 D(V)\ge D(V\cap H).
\]
So if \eqref{BS} fails at $x$ for a basis of $V$, it fails for a basis of $V\cap H$.
\item[(ii)] Suppose $\trdeg_\Q\Q(W)=3n$. Then \eqref{BS} holds at $x$ for every basis of every $V$ with $V\cap H=0$. It holds at $x$ for all $y$ if and only if $H=0$.
\item[(iii)] Under the same hypothesis let $V_1,V_2,\dots$ be spaces whose sum is direct. Then \eqref{BS} fails at $x$ for bases of at most $3n$ of them, and the sum of $-D(V_j)$ over these is at most $3n$. The set
\[
 B=\{y\in\C: y,e^y\in\acl\Q(W)\}
\]
of all $y$ for which \eqref{BS} fails with $M=1$, together with $0$, is a rational vector space contained in $H$, and $\dim B\le3n$.
\item[(iv)] Let $V_0\subset V_1\subset\cdots$ be a tower of tight spaces. Then \eqref{BS} holds at $x$ for bases of $V_i$ if and only if $W$ has transcendence degree $3n$ over $K_{V_i}$. If it fails at one stage, it fails at all later stages.
The degree drops at no more than $3n$ steps, and its eventual value is the transcendence degree of $W$ over $\bigcup_iK_{V_i}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Put $F_V=\acl\Q(V,\exp V,W)$. Then $F_{V+V'}$ is the algebraic closure of $F_VF_{V'}$, and $F_{V\cap V'}\subset F_V\cap F_{V'}$. Submodularity of transcendence degree on algebraically closed fields, and modularity of dimension, give
\begin{equation}\label{sub}
 D(V+V')+D(V\cap V')\le D(V)+D(V').
\end{equation}
Schanuel's conjecture gives $D(V)\ge-3n$, so $D$ has a minimum. By \eqref{sub} the spaces where it is attained are closed under intersection. Hence there is a smallest one, $H$. With $V'=H$ and $D(V+H)\ge D(H)$, \eqref{sub} gives
$D(V)\ge D(V\cap H)$.

The hypothesis of (ii) says $D(0)=0$, and the first assertion follows from (i). If $H=0$ the minimum is $D(0)=0$. Conversely, if the minimum is zero then it is attained at $0$.

In (iii), \eqref{sub} and $D(0)=0$ give $D(V_{j_1}+\dots+V_{j_p})\le\sum_iD(V_{j_i})$ by induction. Take for $V_{j_1},\dots,V_{j_p}$ spaces for which \eqref{BS} fails. The left side is at least $-3n$ and each term on the right is at most $-1$. This proves both bounds.
For $y\neq0$ we have $D(\Q y)=\trdeg_{\Q(W)}\Q(W,y,e^y)-1$, which is negative exactly when $y\in B$. Clearly $B$ is a rational vector space. Independent elements span lines whose sum is direct, so $\dim B\le3n$. If $y\in B\setminus\{0\}$
were not in $H$, (i) would give $D(\Q y)\ge D(0)=0$.

In (iv) tightness gives $D(V_i)=\trdeg_{K_{V_i}}K_{V_i}(W)-3n$, which proves the first assertion. The degrees are nonincreasing since the fields increase, and they are integers between $0$ and $3n$. An algebraic dependence over the union is defined at a finite stage.
\end{proof}

The hypothesis $\trdeg_\Q\Q(W)=3n$ holds for $2\kappa\notin\Z$ by Proposition~\ref{SS}, and for integer $\kappa$, $n=1$ and $|x|=1$ by Theorem~\ref{circle}. In both situations $B\cap\Qb=0$ by the same results. So for these $x$ the conjecture is a question about
one finite-dimensional space. We have no bound for $\dim H$ and no method to compute $H$. The conjecture predicts $H=0$.

For integer $\kappa$ one may restrict to spaces $V$ containing the chosen logarithms. Indeed if $\Lambda$ is their rational span, then $D(V+\Lambda)\le D(V)$, because adjoining $\Lambda$ raises the transcendence degree by at most $\dim(V+\Lambda)-\dim V$.

\begin{remark}[What remains]\label{open}
Conjecture~8.4 of \cite{BKKP} with no Bessel arguments ($n=0$) is Schanuel's conjecture. With $n\ge1$ it remains open in general, already for $M=n=1$, and for integer orders already for $M=0$, $n=1$. Three cases are not covered here:
\begin{enumerate}
\item[(a)] the exceptional points $\pm a$ in Theorem~\ref{fixV} and the exceptional pairs $(x,\ell)$ in Proposition~\ref{line}, which we cannot locate. A first instance for $\kappa=0$ is $x=2$, where one must show that $J_0(2)\log2+A_0(2)$ is transcendental over $\Q(J_0(2),J_0'(2))$;
\item[(b)] the space $H$ in Theorem~\ref{fixx};
\item[(c)] transcendental $x$ in general, in particular the zeros $\beta$ of $J_N$. We do not know that $\beta$ and $J_N'(\beta)$ are algebraically
independent.
\end{enumerate}
For algebraic $x_i$ and $y_j\in\Qb+\cL$ the conjecture would follow for all $\kappa$ if the entries of the $g_\kappa(x_i)$ were algebraically independent over $\EE(\cL)$.

Towers of exponential equations enter only through $y$. They give no information for (c), where values of $E$-functions at transcendental points are needed.
Case (c) contains the input needed for the analogue of Corollary~\ref{fug} in even dimension $2N$, $N\ge1$. The values of $J_N$ are exponential periods,
attached to a connection with an irregular singularity, and are not covered by the theorems for ordinary periods used in \cite{OAI}. One
natural approach would extend those theorems to exponential motives. The proofs in \cite{OAI} use the action of the
Galois group of a number field on $2$-adic \'etale cohomology. We do not know a substitute for this action on the exponential side, and Stokes data
alone do not appear to provide one. For (c) one would also need a version in which the argument varies, as in the passage from algebraic to transcendental
endpoints in \cite{OAI}.
\end{remark}

\paragraph{AI assistance.} Claude (Anthropic) developed the proofs, ran the numerical checks in the ancillary script and
wrote the text under the author's direction. No part has been checked and understood by a human, and the results have not been refereed.

\end{document}